\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\numberwithin{equation}{section}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[pdftitle={Proper sample compression schemes for VC classes},pdfauthor={Artem Chernikov},hidelinks]{hyperref}
\setlist{itemsep=2pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{fact}[theorem]{Fact}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\constof}[1]{C_{\ref*{#1}}}
\DeclareMathOperator{\VC}{VC}
\DeclareMathOperator{\dom}{dom}
\newcommand{\C}{\mathcal C}
\newcommand{\Z}{\mathcal Z}
\newcommand{\E}{\mathcal E}
\newcommand{\bits}{\{0,1\}}
\title{Proper sample compression schemes for VC classes}
\author{Artem Chernikov}
\date{}
\begin{document}
\maketitle
\vspace{-1.3em}
\begin{abstract}
Every nonempty binary concept class of VC dimension at most $d$ admits a labeled sample compression scheme of total size $2^{O(d)}$ which is additionally proper, i.e., its reconstruction map always returns a member of the original class.
\end{abstract}

\section{Introduction}
Sample compression, introduced by Littlestone and Warmuth \cite{LW}, asks how much of a labeled sample one must retain to recover all its labels. A compression scheme specifies a small subsample, possibly together with a bounded amount of side information, from which a fixed reconstruction map produces a hypothesis consistent with the original sample. Under the usual measurability assumptions, such schemes give generalization bounds in the PAC framework \cite{Valiant,FW}. Motivated by the VC characterization of binary PAC learnability \cite{VC,BEHW}, Littlestone and Warmuth asked whether every class of VC dimension $d$ admits a compression scheme of size bounded solely in terms of $d$.

Early boosting schemes retained $O(d\log n)$ examples from a sample of size $n$ \cite{Freund,HelmboldWarmuth,FW}. By finitizing a model-theoretic result of Chernikov and Simon \cite{CS}, Livni and Simon \cite{LS} gave a bound independent of $n$ assuming that certain classes obtained from the original incidence relation by Boolean operations and projection have finite VC dimension. For a class of $M$ concepts and fixed $d$, Moran, Shpilka, Wigderson, and Yehudayoff \cite{MSWY} retained $O_d(\log\log M)$ examples. Moran and Yehudayoff \cite{MY} obtained the first bound depending only on $d$ for arbitrary VC classes, showing that total size $2^{O(d)}$ suffices. Eshel and Kaplan~\cite{EK} showed that the reconstruction function can be chosen to be first-order definable in the language of the incidence relation for the VC class. Cai et al.~\cite{Cai} recently provided a nearly quadratic bound in $d$ for ordinary compression. The linear bound conjectured by Floyd and Warmuth \cite{FW} remains open.

Here we consider \emph{proper} compression, where the reconstructed hypothesis belongs to the given class. Several special cases were known on finite domains. Proper labeled schemes of size $d$ are known for extremal classes \cite{MW}, topes of complexes of oriented matroids \cite{CKP}, finite intersection-closed classes~\cite{DKSZ}, and maximum classes \cite{FW} (even with the labels omitted \cite{CCMW}). Balls of arbitrary radius in trees, cycles, interval graphs, trees of cycles, and cube-free median graphs admit constant-size proper labeled schemes \cite{CCMRV}. In any finite graph of treewidth or clique-width at most $t$, the class of balls admits a proper scheme of size $O(t\log t)$ \cite{BHMR}. In a finite connected graph with clique number $\omega$, the monophonic halfspaces admit a stable proper labeled scheme of size at most $4\omega$~\cite{BCET}. Below we mostly follow the notation of \cite[Section 1.2]{MY}.

\begin{definition}\label{def:scheme}
Let $\varnothing\ne\C\subseteq\bits^X$. For $B\subseteq X$, write $\C|_B\coloneqq \{c|_B:c\in\C\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A finite set $B\subseteq X$ is \emph{shattered} if $\C|_B=\bits^B$. The VC dimension $\VC(\C)$ is the largest size of a finite shattered set, or $\infty$ if these sizes are unbounded.
\item A \emph{sample} is a pair $(B,\ell)$ with $B\subseteq X$ finite and $\ell:B\to\bits$. It is \emph{realizable} if $\ell\in\C|_B$. Write $L_\C(\infty)$ for the set of realizable samples and $L_\C(k)$ for those with $|B|\le k$.
\item A \emph{labeled sample compression scheme} with kernel size $k$ and finite nonempty side-information set $I$ consists of a compression map $\kappa$ and a reconstruction map $\rho$
\[
 \kappa:L_\C(\infty)\longrightarrow L_\C(k)\times I,
 \qquad \rho:L_\C(k)\times I\longrightarrow\bits^X,
\]
so that for each $(B,\ell)\in L_\C(\infty)$ there is a subset $T\subseteq B$ of size at most $k$ and a tag $i\in I$ such that
\[
 \kappa(B,\ell)=((T,\ell|_T),i),\qquad \rho(\kappa(B,\ell))|_B=\ell.
\]
\item The scheme is \emph{proper} if the range of $\rho$ is contained in $\C$.
\item The \emph{total size} of the scheme is $k+\log_2|I|$.
\end{enumerate}
\end{definition}

Answering a question of Ben-David et al.~\cite[Section 3]{BDHMSY}, we prove the following.

\begin{theorem}\label{thm:main}
There is an absolute constant $K>0$ such that for every integer $d\ge 0$ and every set $X$, every nonempty binary concept class $\C\subseteq\bits^X$ of VC dimension at most $d$ admits a proper labeled sample compression scheme of total size at most $2^{Kd}$. Moreover, for each well-order $\prec$ on $\C$, the scheme can be chosen so that $\rho(\kappa(B,\ell))=\min_{\prec}\{c\in\C:c|_B=\ell\}$ for every realizable sample $(B,\ell)$.
\end{theorem}

This also gives a monotone compression scheme for $\C$ of size $2^{O(d)}$ in the sense of \cite[Section~3]{BDHMSY} (using the equivalence observed there) and shows that every class of finite VC dimension belongs to the communication class $\mathrm{NP}$ of Kane et al.~\cite[Definition~2]{KLMY}, answering their question.

\begin{remark}
The ``moreover'' clause of Theorem~\ref{thm:main} recovers the $\prec$-least concept consistent with the full sample, as in the PAC learner of~\cite{BEHW} (see also~\cite{AV,SZ}). Proper ordered compression schemes considered in~\cite{DKSZ} additionally require the retained subsample to have the same $\prec$-least consistent concept as the full sample (with their order convention reversed). By~\cite[Example~6]{DKSZ}, this additional requirement can force unbounded size even for classes of VC dimension one.
\end{remark}

\paragraph{Proof outline.}
We first describe the proof for finite $X$. Section~\ref{sec:arbitrary} extends the construction to arbitrary $X$ with the same bounds by an adaptation of the compactness argument of Ben-David and Litman~\cite{BDL}. Moran and Yehudayoff \cite{MY} reconstruct by majority vote. In our proof a majority vote gives an intermediate partial labeling, and the reconstruction map returns a member of $\C$. For each nonempty subclass $\Z\subseteq\C$, we construct two inclusion-preserving maps $R_\Z:2^X\to 2^\Z$ and $P_\Z:2^X\to 2^X$ (Definition~\ref{def:descriptions}). For $T\subseteq X$, the sets $R_\Z(T)$ and $P_\Z(T)$ consist of the candidate concepts and test points available from $T$, respectively. By Lemma~\ref{lem:availability}, each such concept or point is already available from some $T_0\subseteq T$ of size bounded in terms of $d$, and both $|R_\Z(T)|$ and $|P_\Z(T)|$ are bounded in terms of $|T|$ and $d$.

The main step is Lemma~\ref{lem:dimension-descent}. Fix a linear order $\prec$ on $\C$. Given a sample $(B,\ell)$ realizable in $\Z$ with $r\coloneqq\VC(\Z|_B)>0$, let $a$ be its $\prec$-least extension in $\Z$. Then either $a\in R_\Z(B)$, or there is a set $F\subseteq P_\Z(B)$ of size bounded in terms of $d$ such that $\{c\in\Z:c|_F=a|_F\}$ has VC dimension strictly less than $r$ on $B$. If no such $F$ exists, Lemmas~\ref{lem:maj} and~\ref{lem:support} give a partial labeling $h$ agreeing with $a$ on $B$ and at every point where Lemma~\ref{lem:correct} tests $h$ for disagreement. Lemma~\ref{lem:correct} then forces $a$ to extend $h$. Every extension of $h$ agrees with the sample, so $a$ is the $\prec$-least such extension in $\Z$ and belongs to $R_\Z(B)$. At dimension zero, $a=\min_{\prec}\Z$.

Starting with the full class $\C$, at most $d$ such restrictions, each reducing the VC dimension on $B$, suffice to obtain the $\prec$-least concept agreeing with the sample, since it is also the $\prec$-least extension in every subclass containing it. By Lemma~\ref{lem:availability}, retaining boundedly many points for each test point used in the restrictions and for the final candidate gives a set $T\subseteq B$ of size $2^{O(d)}$ (Lemma~\ref{lem:retained-set}). The decoder enumerates all admissible restrictions and their candidate concepts using $T$ alone (Definition~\ref{def:candidate-tree}). By Lemma~\ref{lem:candidate-count}, the position of the desired concept in this list is specified by $2^{O(d)}$ bits.

An important ingredient in Lemma~\ref{lem:correct} is a polynomial strengthening of Matou\v{s}ek's $(p,q)$-theorem for VC classes (Lemma~\ref{lem:pq}). Matou\v{s}ek's qualitative theorem underlies the aforementioned compression argument in theories without the independence property (NIP) \cite{CS}, and plays an important role in further model-theoretic developments \cite{KaplanPQ,BKS,BKR}.

\section{A polynomial \texorpdfstring{$(p,q)$}{(p,q)}-theorem for VC families}\label{sec:estimates}
\begin{definition}
Until Section~\ref{sec:arbitrary}, fix a finite set $X$, an integer $d\ge1$, a nonempty class $\C\subseteq\bits^X$ with $\VC(\C)\le d$, and a linear order $\prec$ on $\C$.
\end{definition}

Write $[j]\coloneqq\{1,\ldots,j\}$. For finite sets $I$ and $Y$, an \emph{indexed family} $\E\coloneqq(E_i)_{i\in I}$ of subsets of $Y$ assigns a set $E_i\subseteq Y$ to each $i\in I$, allowing repetitions. Its dual is the indexed family $\E^*\coloneqq(R_y)_{y\in Y}$ of subsets of $I$, where $R_y\coloneqq\{i\in I:y\in E_i\}$. For an indexed family, the VC dimension and shatter function refer to those of the underlying family of distinct sets. Let $\pi_{\E}$ be the shatter function of $\E$, i.e., $\pi_{\E}(t)$ is the maximum of $|\{E_i\cap B:i\in I\}|$ over $B\subseteq Y$ with $|B|\le t$. Let $\pi^*_{\E}\coloneqq\pi_{\E^*}$ denote the dual shatter function of $\E$. The following is standard.

\begin{lemma}\label{lem:vc-bounds}
Let $\E\coloneqq(E_i)_{i\in I}$ be an indexed family of subsets of $Y$, with $I,Y$ finite and nonempty and $\VC(\E)\le s$ for an integer $s\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item For $H\subseteq A\subseteq Y$, put $D_i\coloneqq(E_i\cap A)\mathbin{\triangle}H$ for $i\in I$. The indexed family $\mathcal D\coloneqq(D_i)_{i\in I}$ shatters precisely the subsets of $A$ shattered by $\E$. In particular, $\VC(\mathcal D)\le\VC(\E)$.
\item Put $D\coloneqq2^{s+1}-1$. Then $\VC(\E^*)\le D$, $\pi_{\E}(t)\le(t+1)^s$ and $\pi^*_{\E}(t)\le(t+1)^D$ for $t\ge1$.
\item For an integer $m\ge1$, let $\mathcal U\coloneqq(U_\alpha)_{\alpha\in I^m}$ be the indexed family of all $m$-fold unions, where $U_\alpha\coloneqq\bigcup_{k=1}^m E_{\alpha_k}$ for $\alpha=(\alpha_1,\ldots,\alpha_m)\in I^m$. If $\VC(\E^*)\le s^*$ and $s^*\ge1$, then $\VC(\mathcal U)=O(ms\log(2m))$ and $\VC(\mathcal U^*)=O(s^*\log(2m))$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $B\subseteq A$, we have $D_i\cap B=(E_i\cap B)\mathbin{\triangle}(H\cap B)$. Taking the symmetric difference with $H\cap B$ permutes the subsets of $B$, proving (i). Part (ii) follows from Assouad's dual VC bound \cite[Proposition~2.12]{Assouad} and the Sauer--Shelah lemma \cite{Sauer,Shelah} applied to $\E$ and $\E^*$.

For (iii), taking unions of traces gives $\pi_{\mathcal U}(t)\le\pi_{\E}(t)^m$. Fix $J\subseteq I^m$ of size at most $t$ and put $W\coloneqq\{\alpha_k:\alpha\in J,\ k\in[m]\}$. For $y\in Y$, its trace $A_y\coloneqq\{i\in W:y\in E_i\}$ determines $\{\alpha\in J:y\in U_\alpha\}=\{\alpha\in J:\alpha_k\in A_y\text{ for some }k\in[m]\}$. Since $|W|\le mt$, we have $\pi^*_{\mathcal U}(t)\le\pi^*_{\E}(mt)$.

If $\mathcal U$ shatters $t\ge ms$ points, Sauer--Shelah gives $2^t\le(et/s)^{ms}$. If $\mathcal U^*$ shatters $t\ge s^*$ indices, it gives $2^t\le(emt/s^*)^{s^*}$. Put $z\coloneqq t/(ms)$ or $z\coloneqq t/s^*$, respectively. Then $2^z\le emz$, so $z=O(\log(2m))$ since $\log_2 z\le z/2$ for $z\ge4$. This proves (iii).
\end{proof}

For a finite nonempty set $S$, let $\Delta(S)$ denote the set of probability distributions on $S$.

\begin{fact}[von Neumann's minimax theorem \cite{vonNeumann}]\label{fact:minimax}
Let $M$ be a real matrix with finite nonempty row and column index sets $I$ and $Y$. Then
\[
 \min_{\mu\in\Delta(I)}\max_{y\in Y}\sum_{i\in I}\mu(i)M_{iy}
   =\max_{\nu\in\Delta(Y)}\min_{i\in I}\sum_{y\in Y}\nu(y)M_{iy}.
\]
The common value is called the \emph{value} of $M$.
\end{fact}

Moran and Yehudayoff \cite{MY} use the following consequence of the $\varepsilon$-approximation theorem of Vapnik and Chervonenkis \cite{VC}. Fact~\ref{fact:vc-minimax} uses the improved bound in \cite{Talagrand,LLS}. We write $C_\nu$ for a constant supplied by statement $\nu$. When it depends on $d$, we write $C_\nu(d)$ and suppress the argument once $d$ is fixed.

\begin{fact}\label{fact:vc-minimax}
Let $\E\coloneqq(E_i)_{i\in I}$ be an indexed family of subsets of $Y$, with $I,Y$ finite and nonempty. Write $R_y\coloneqq\{i\in I:y\in E_i\}$ for $y\in Y$. The incidence matrix $M$ of $\E$ has rows $i\in I$, columns $y\in Y$, and entries $M_{iy}\coloneqq\mathbf{1}_{\{y\in E_i\}}$. Let $v$ be its value, and put $s\coloneqq\VC(\E)$ and $s^*\coloneqq\VC(\E^*)$. There is an absolute constant $\constof{fact:vc-minimax}>0$ such that \textup{(i)} and \textup{(ii)} hold for every $0<\varepsilon<1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are columns $(y_j)_{j\in[m]}\in Y^m$, with $1\le m\le \constof{fact:vc-minimax}(s+1)/\varepsilon^2$, such that $|\{j\in[m]:y_j\in E_i\}|/m\ge v-\varepsilon$ for every $i\in I$.
\item There are rows $(i_j)_{j\in[n]}\in I^n$, with $1\le n\le \constof{fact:vc-minimax}(s^*+1)/\varepsilon^2$, such that $|\{j\in[n]:i_j\in R_y\}|/n\le v+\varepsilon$ for every $y\in Y$.
\end{enumerate}
\end{fact}
\begin{proof}
By Fact~\ref{fact:minimax} there are distributions $\nu$ on $Y$ and $\mu$ on $I$ such that $\nu(E_i)\ge v$ for all $i\in I$ and $\mu(R_y)\le v$ for all $y\in Y$. Apply the $\varepsilon$-approximation theorem to $(\E,\nu)$ for (i) and to $(\E^*,\mu)$ for (ii) \cite[Theorem~2.1 and Lemma~2.2]{MY}.
\end{proof}

\begin{definition}\label{def:transversal-pq}
Let $\E\coloneqq(E_i)_{i\in I}$ be an indexed family of subsets of $Y$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A set $T\subseteq Y$ is a \emph{transversal} of $\E$ if $T\cap E_i\ne\varnothing$ for every $i\in I$.
\item For integers $p\ge q\ge1$, the indexed family $\E$ has the \emph{$(p,q)$-property} if among any $p$ pairwise distinct sets $E_{i_1},\ldots,E_{i_p}$ some $q$ have a common point.
\end{enumerate}
\end{definition}

Matou\v{s}ek proved that if a family has dual shatter function $\pi^*(m)=o(m^q)$, then for each $p\ge q$ its finite subfamilies of nonempty sets with the $(p,q)$-property have uniformly bounded transversal size \cite[Theorem~4]{Mat}. He deduces his $(p,q)$-theorem from his fractional Helly theorem by following the proof of the $(p,q)$-theorem of Alon and Kleitman for families of convex sets \cite{AK} (their proof uses linear programming duality and weak $\varepsilon$-nets, whose roles here are supplied by Fact~\ref{fact:vc-minimax}). Lemma~\ref{lem:pq} records an explicit quantitative refinement.

\begin{fact}[{Matou\v{s}ek's fractional Helly bound \cite[Theorem~2]{Mat}}]\label{fact:frac-helly}
Let $\E\coloneqq(E_i)_{i\in I}$ be a finite indexed family of subsets of $Y$ with dual shatter function $\pi^*$. Let $1\le q\le t$ be integers with $t\ge2$, and suppose $0<\alpha\le1$ satisfies $4\pi^*(t)<\alpha\binom tq$. For $n\ge2t^2$, let $(i_1,\ldots,i_n)\in I^n$. If at least $\alpha\binom nq$ of the $q$-element subsets $J\subseteq[n]$ satisfy $\bigcap_{j\in J}E_{i_j}\ne\varnothing$, then some $y\in Y$ satisfies $|\{j\in[n]:y\in E_{i_j}\}|\ge n/(2t)$.
\end{fact}

\begin{proof}
Under the hypothesis $4\pi^*(t)<\alpha\binom tq$, Matou\v{s}ek's argument gives a point common to at least $\beta n$ entries for $\beta\coloneqq1/(2t)$, provided $n\beta\ge t$. This last condition is precisely $n\ge2t^2$. The argument applies to repeated indices because the traces on any $t$ positions of the tuple are determined by at most $t$ distinct indices.
\end{proof}

\begin{lemma}[A polynomial $(p,q)$-theorem]\label{lem:pq}
There is an absolute integer $\constof{lem:pq}\ge1$ with the following property. Let $\E\coloneqq(E_i)_{i\in I}$ be a nonempty finite indexed family of nonempty subsets of a finite set $Y$, with $\VC(\E)\le d$ and $\pi^*_{\E}(m)\le(m+1)^s$ for all $m\ge1$, where $d,s\ge1$. If $\E$ has the $(p,q)$-property for integers $p\ge q>s$, then it has a transversal of size $O_{d,s,q}(p^{2q/(q-s)})$, and of size at most $\constof{lem:pq}(d+1)p^4$ if $q\ge2s$.
\end{lemma}
\begin{proof}
Put $t\coloneqq\lceil(32p)^{q/(q-s)}\rceil$ and $\alpha\coloneqq q!/(2p)^q$. Since $t^{q-s}\ge(32p)^q$ and $t\ge2q$, we have
\[
 4\pi^*_{\E}(t)\le4(2t)^s<8^qt^s\le(t/(4p))^q\le\alpha\binom tq .
\]
Let $v$ be the value of the incidence matrix of $\E$. Take $(i_1,\ldots,i_n)\in I^n$ from Fact~\ref{fact:vc-minimax}(ii) for $\varepsilon\coloneqq1/(8t)$. Put $m\coloneqq nt^2$, $r\coloneqq2pt^2$, and $N\coloneqq nr=2pm\ge2t^2$. Define an indexed family $(F_j)_{j\in[N]}$ of subsets of $Y$ by $F_{(h-1)r+a}\coloneqq E_{i_h}$ for $h\in[n]$ and $a\in[r]$ (so each occurrence of a set in $(E_{i_1},\ldots,E_{i_n})$ is repeated $r$ times). For $H_y\coloneqq\{j\in[N]:y\in F_j\}$ we have
\[
 \frac{|H_y|}{N}
 =\frac{r\,|\{h\in[n]:y\in E_{i_h}\}|}{rn}\le v+\varepsilon
 \qquad\text{for all }y\in Y.
\]
Suppose $v+\varepsilon<1/(2t)$. We claim that there are $m$-element sets $B_1,\ldots,B_p\subseteq[N]$ such that the families $\{F_j:j\in B_b\}$, $b\in[p]$, are pairwise disjoint.
For each $A\in\{F_1,\ldots,F_N\}$ put $C_A\coloneqq\{j\in[N]:F_j=A\}$. Taking any $y\in A$ gives $C_A\subseteq H_y$, so $|C_A|<N/(2t)\le m$. To choose $B_b$, take unused sets $C_A$ until their union $U$ first contains at least $m$ indices. Since the last set added has size less than $m$, we have $m\le|U|<2m$. Choose any $m$ indices in $U$ for $B_b$ and discard all of $U$. Before step $b\le p$ at least $N-2m(b-1)\ge2m$ indices remain, so all $p$ steps are possible. Discarding $U$ removes every copy of each set represented in $B_b$, proving the claim.
Now for each $(j_1,\ldots,j_p)\in B_1\times\cdots\times B_p$, the $(p,q)$-property gives some $J\subseteq\{j_1,\ldots,j_p\}$ of size $q$ with $\bigcap_{j\in J}F_j\ne\varnothing$. Each such $J$ occurs in at most $m^{p-q}$ of the $m^p$ choices, since it specifies the choice of $j_b$ for $q$ indices $b$. Thus at least $m^q\ge\alpha\binom Nq$ of the $q$-subsets of $[N]$ satisfy this intersection condition. Fact~\ref{fact:frac-helly} gives $y\in Y$ with $|H_y|/N\ge 1/(2t)$, contradicting $|H_y|/N\le v+\varepsilon<1/(2t)$.

Consequently $v-\varepsilon\ge1/(2t)-2\varepsilon=1/(4t)$. Fact~\ref{fact:vc-minimax}(i) gives $(y_1,\ldots,y_k)\in Y^k$ with $k\le \constof{fact:vc-minimax}(d+1)(8t)^2$ and $|\{j\in[k]:y_j\in E_i\}|/k\ge v-\varepsilon>0$ for every $i\in I$. Hence $T\coloneqq\{y_j:j\in[k]\}$ meets every $E_i$. The bound on $k$ gives the claimed estimates, since $t\le(32p)^2$ when $q\ge2s$.
\end{proof}

\section{Construction of the scheme}\label{sec:descent}
\subsection{Testing for disagreement with the \texorpdfstring{$\prec$}{\textprec}-least consistent concept}\label{sec:correction}
\begin{definition}
A \emph{partial labeling} on $X$ is a map $h:A\to\bits$ with domain $\dom h\coloneqq A\subseteq X$.
\end{definition}

\begin{lemma}\label{lem:correct}
There is a positive integer $\constof{lem:correct}(d)=O(d)$ with the following property. For every nonempty $\Z\subseteq\C$ and every partial labeling $h:A\to\bits$, there is an inclusion-preserving map $P:2^X\to 2^A$ such that, whenever $B\subseteq A$ and $h|_B\in\Z|_B$, the $\prec$-least concept $a\in\Z$ agreeing with $h$ on $B$ satisfies
\[
 a|_{P(B)}=h|_{P(B)}\quad\Longrightarrow\quad a|_A=h.
\]
For every $T\subseteq X$, each $y\in P(T)$ belongs to $P(T_0)$ for some $T_0\subseteq T$ of size at most $\constof{lem:correct}$, and $|P(T)|\le(|T|+2)^{\constof{lem:correct}}$.
\end{lemma}
\begin{proof}
For $c\in\Z$ put $E_c\coloneqq\{x\in A:c(x)\ne h(x)\}$. Let $I\coloneqq\{c\in\Z:E_c\ne\varnothing\}$ and let $\E\coloneqq(E_c)_{c\in I}$. If $I=\varnothing$, take $P(T)\coloneqq\varnothing$ for all $T\subseteq X$. Otherwise, by Lemma~\ref{lem:vc-bounds}(i)--(ii), $\E$ has VC dimension at most $d$ and dual shatter function at most $(t+1)^D$, where $D\coloneqq 2^{d+1}-1$. Let $K\coloneqq 2D-1$.

Put $n_1\coloneqq K+1$ and $n_{j+1}\coloneqq n_j^2$ for $j\ge1$. Let $I_j$ be the longest initial segment of $(I,\prec)$ for which $\E_j\coloneqq(E_c)_{c\in I_j}$ has the $(n_j+1,K+1)$-property. The property holds trivially for any family with at most $n_j$ distinct sets, so $I_j\ne\varnothing$ and $I_j=I$ once $n_j\ge |I|$. Let $m$ be the least $j$ with $I_j=I$. Since $K+1=2D$, Lemma~\ref{lem:pq} gives, for each $j\in[m]$, a transversal $V_j\subseteq A$ of $\E_j$ with $|V_j|\le \constof{lem:pq}(d+1)(n_j+1)^4\le Hn_j^4$, where $H\coloneqq16\constof{lem:pq}(d+1)$.

For $1\le j<m$, let $b_j\coloneqq\min_{\prec}(I\setminus I_j)$. By maximality of $I_j$, there is a collection $\mathcal W$ of $n_j+1$ distinct sets from $\{E_c:c\in I_j\cup\{b_j\}\}$ such that each $x\in A$ belongs to at most $K$ of them. Since $\E_j$ has the $(n_j+1,K+1)$-property, $E_{b_j}\in\mathcal W$. Set $W_j\coloneqq\mathcal W\setminus\{E_{b_j}\}$, so $W_j$ consists of $n_j$ members of $\E_j$. Since each $x\in A$ belongs to at most $K$ members of $W_j$, choose $f_j:A\times[K]\to W_j$ such that $\{E\in W_j:x\in E\}\subseteq\{f_j(x,b):b\in[K]\}$ for every $x\in A$. Since $|V_{j+1}|\le Hn_j^8=H|W_j|^8$, we can choose some $\gamma_j:V_{j+1}\to W_j^8$ with fibers of size at most $H$.

For $T\subseteq X$ put $U_T\coloneqq(T\cap A)\times[K]$ and define
\begin{align}
 J(T)&\coloneqq\{1\le j<m:\exists u,v\in U_T,\ f_j(u)\ne f_j(v),\
             f_i(u)=f_i(v)\text{ for all }1\le i<j\},\label{eq:first-difference}\\
 P(T)&\coloneqq V_1\cup\bigcup_{j\in J(T)}\{y\in V_{j+1}:\gamma_j(y)\in f_j(U_T)^8\}.\label{eq:test-points}
\end{align}

Suppose that $1\le j<m$ and $f_j(U_T)=W_j$, so $|f_j(U_T)|=n_j$. The map $u\mapsto(f_i(u))_{1\le i<j}$ takes at most $\prod_{1\le i<j}n_i=n_j/n_1<n_j$ values on $U_T$, using $n_{i+1}=n_i^2$. Hence some $u,v\in U_T$ satisfy $f_i(u)=f_i(v)$ for every $1\le i<j$ and $f_j(u)\ne f_j(v)$. Thus $j\in J(T)$. For every $y\in V_{j+1}$ we have $\gamma_j(y)\in W_j^8=f_j(U_T)^8$, so the union indexed by $J(T)$ in \eqref{eq:test-points} contains $V_{j+1}$.

Fix $B\subseteq A$ with $h|_B\in\Z|_B$, and let $a$ be the $\prec$-least concept in $\Z$ agreeing with $h$ on $B$. Suppose $a|_A\ne h$. Then $E_a\ne\varnothing$ and $a\in I=I_m$, so there is a least $r\in[m]$ with $a\in I_r$. If $r=1$, then $V_r\subseteq P(B)$ by definition. If $r>1$, every $c\in I_{r-1}$ precedes $a\in I_r\setminus I_{r-1}$ since the $I_j$ are increasing initial segments of $(I,\prec)$. Thus $B$ meets $E_c$ by the $\prec$-minimality of $a$. In particular, for each $E\in W_{r-1}$ there is an $x\in B\cap E$. By definition of $f_{r-1}$, there is some $b\in[K]$ with $f_{r-1}(x,b)=E$. Since $(x,b)\in B\times[K]=U_B$, we have $W_{r-1}\subseteq f_{r-1}(U_B)\subseteq W_{r-1}$. The preceding paragraph now gives $V_r\subseteq P(B)$. In either case, $E_a$ belongs to $\E_r$ because $a\in I_r$. Since $V_r$ is a transversal of $\E_r$, choose $y\in V_r\cap E_a$. Then $y\in P(B)$ and $a(y)\ne h(y)$, as required.

Both $J(T)$ and $f_j(U_T)$ increase with $T$, so $P$ preserves inclusions. Each $y\in V_1$ belongs to $P(\varnothing)$. For each $j\in J(T)$ and $w\in f_j(U_T)^8$, take $u,v,z_1,\ldots,z_8\in U_T$ such that $j=\min\{1\le i<m:f_i(u)\ne f_i(v)\}$ and $w=(f_j(z_1),\ldots,f_j(z_8))$. Such $u,v$ exist by \eqref{eq:first-difference}, and each coordinate of $w$ belongs to $f_j(U_T)$. Let $\pi:A\times[K]\to A$ be the projection given by $\pi(x,b)\coloneqq x$, and put $T_0\coloneqq\{\pi(u),\pi(v),\pi(z_1),\ldots,\pi(z_8)\}\subseteq T\cap A$. Then $|T_0|\le10$ and all ten entries lie in $U_{T_0}$, so $j\in J(T_0)$ and $w\in f_j(U_{T_0})^8$. By \eqref{eq:test-points}, $\gamma_j^{-1}(\{w\})\subseteq P(T_0)$. The first two entries determine $j$ by the minimum above, and the last eight then determine $w$. Hence there are at most $|U_T|^{10}$ such pairs $(j,w)$, each contributing at most $H$ points. Thus $|P(T)|\le Hn_1^4+H(K|T|)^{10}\le Hn_1^{10}(|T|+1)^{10}$. Taking $\constof{lem:correct}(d)\coloneqq10+\lceil\log_2(Hn_1^{10})\rceil$ gives both bounds, since $H=O(d)$ and $\log_2 n_1=O(d)$.
\end{proof}

\subsection{Partial labelings determined by sampled points}
The dimension descent will choose a tentative labeling from a tuple of shattered subsets of the sample. Each subset is accompanied in the proof by concepts witnessing that it is shattered. The next lemma bounds how many such tuples of concepts suffice. Its proof uses the majority argument of Moran and Yehudayoff \cite[Claim~3.1]{MY}, based on minimax and VC approximation (similar arguments are used in~\cite{EK} and, via the $(p,q)$-theorem, in~\cite{BKS}).

\begin{lemma}\label{lem:maj}
For each integer $d\ge1$ there is a positive integer $\constof{lem:maj}(d)=O(d2^d)$ with the following property. Let $\C\subseteq\bits^X$ have $\VC(\C)\le d$. Fix $a\in\C$, $Y\subseteq X$, and a nonempty finite set $I$. Put $m\coloneqq2^d$. For each $i\in I$, let $m_i\in[m]$ and $w_i\coloneqq(c_{i,j})_{j\in[m_i]}\in\C^{m_i}$, and define
\[
 E_i\coloneqq\{y\in Y:c_{i,j}(y)\ne a(y)\text{ for some }j\in[m_i]\}.
\]
Put $\E\coloneqq(E_i)_{i\in I}$. Then either $\E$ has a transversal of size at most $d\,\constof{lem:maj}$, or there is a sequence $(i_1,\ldots,i_u)\in I^u$ of length $1\le u\le\constof{lem:maj}$ such that $|\{j\in[u]:y\in E_{i_j}\}|<u/2$ for every $y\in Y$.
\end{lemma}
\begin{proof}
If $Y=\varnothing$, take $u\coloneqq1$ and any $i_1\in I$. Otherwise let $\mathcal D\coloneqq(D_c)_{c\in\C}$, where $D_c\coloneqq\{y\in Y:c(y)\ne a(y)\}$. Lemma~\ref{lem:vc-bounds}(i)--(ii) gives $\VC(\mathcal D)\le d$ and $\VC(\mathcal D^*)\le 2^{d+1}-1$. Each $E_i=\bigcup_{j=1}^{m_i}D_{c_{i,j}}$ belongs to the family of all $m$-fold unions from $\mathcal D$, since its last set can be repeated $m-m_i$ times. Lemma~\ref{lem:vc-bounds}(iii) therefore gives $\VC(\E)=O(d^2 2^d)$ and $\VC(\E^*)=O(d2^d)$.

Apply Fact~\ref{fact:vc-minimax} to $\E$ with $\varepsilon\coloneqq1/8$. If the incidence matrix of $\E$ has value $v\ge1/4$, each $E_i$ contains at least $1/8$ of the points in \textup{(i)}, so these points form a transversal. Otherwise \textup{(ii)} gives $|\{j\in[u]:y\in E_{i_j}\}|/u<3/8$ for every $y\in Y$. Since $\varepsilon^{-2}=64$, part~(i) uses at most $64\constof{fact:vc-minimax}(\VC(\E)+1)$ points and part~(ii) at most $64\constof{fact:vc-minimax}(\VC(\E^*)+1)$ indices. By the preceding dimension estimates these lengths are at most $cd^2 2^d$ and $cd2^d$, respectively, for an absolute $c\ge2$. Take $\constof{lem:maj}(d)\coloneqq\lceil cd2^d\rceil$.
\end{proof}

Take $\constof{lem:maj}(d)$ as in Lemma~\ref{lem:maj}. Write $\binom Xr$ for the set of $r$-element subsets of $X$.

\begin{definition}\label{def:supported-labeling}
Fix $\varnothing\ne\Z\subseteq\C$, $r\in[d]$, $u\in[\constof{lem:maj}]$ and $\mathbf S\coloneqq(S_1,\ldots,S_u)\in(\binom Xr)^u$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item For $y\in X$ and $e\in\bits$ let $\Z_{y,e}\coloneqq\{c\in\Z:c(y)=e\}$ and $I_e(y)\coloneqq\{i\in[u]:\Z_{y,e}\text{ shatters }S_i\}$. The bit $e$ is \emph{supported at $y$} if $y\in U_e$, where $U_e\coloneqq\{y\in X:|I_e(y)|>u/2\}$.
\item The partial labeling associated to $(\Z,\mathbf S)$ is
\[
 h_{\Z,\mathbf S}:X\setminus(U_0\cap U_1)\longrightarrow\bits,\qquad
 h_{\Z,\mathbf S}(y)\coloneqq\mathbf 1_{U_1}(y).
\]
In particular $h_{\Z,\mathbf S}(y)=0$ when $y\notin U_0\cup U_1$.
\item For $S\subseteq X$, a \emph{witness} for shattering $S$ by $\Z$ is a tuple $(c_\eta)_{\eta\in\bits^S}$ with $c_\eta\in\Z$ and $c_\eta|_S=\eta$ for every $\eta\in\bits^S$.
\end{enumerate}
\end{definition}

Related rules for inferring a label from the sets shattered by the two restrictions of a class occur in active learning and prediction with abstention \cite{HannekeActivized,GHMS}.

\begin{lemma}\label{lem:support}
Let $\Z,r,u,\mathbf S$ be as in Definition~\ref{def:supported-labeling}. Suppose $B\subseteq X$, $\VC(\Z|_B)=r$ and $S_i\subseteq B$ for all $i\in[u]$. Then $B\subseteq\dom h$ for $h\coloneqq h_{\Z,\mathbf S}$. Suppose further that the tuple $(c_{i,\eta})_{\eta\in\bits^{S_i}}$ witnesses shattering of $S_i$ by $\Z$ for each $i$. For $y\in\dom h$ and $e\in\bits$, we have $h(y)=e$ whenever
\begin{equation}\label{eq:witness-majority}
 \bigl|\{i\in[u]:c_{i,\eta}(y)=e\ \text{for every }\eta\in\bits^{S_i}\}\bigr|>u/2.
\end{equation}
\end{lemma}
\begin{proof}
Suppose some $b\in B$ belongs to $U_0\cap U_1$, i.e., both bits are supported at $b$. Since $|I_0(b)|+|I_1(b)|>u$, some $i\in[u]$ belongs to both $I_0(b)$ and $I_1(b)$. Thus both $\Z_{b,0}$ and $\Z_{b,1}$ shatter $S_i$. In particular $b\notin S_i$, since each subclass is constant at $b$. Fix any labeling $\eta:S_i\cup\{b\}\to\bits$ and put $e\coloneqq\eta(b)$. Since $\Z_{b,e}$ shatters $S_i$, some $c\in\Z_{b,e}$ satisfies $c|_{S_i}=\eta|_{S_i}$. By definition $c(b)=e=\eta(b)$, so $c|_{S_i\cup\{b\}}=\eta$. Hence $\Z$ shatters the $(r+1)$-element subset $S_i\cup\{b\}$ of $B$, contradicting $\VC(\Z|_B)=r$. Thus $B\subseteq\dom h$.

For the second assertion, each index $i\in[u]$ counted in \eqref{eq:witness-majority} belongs to $I_e(y)$, since for every $\eta\in\bits^{S_i}$ the concept $c_{i,\eta}$ belongs to $\Z_{y,e}$ and restricts to $\eta$ on $S_i$. Hence $|I_e(y)|>u/2$, so $e$ is supported at $y$. Since $y\in\dom h$, it follows that $h(y)=e$.
\end{proof}

\begin{definition}\label{def:descriptions}
Fix a nonempty subclass $\Z\subseteq\C$. For each partial labeling $h$, fix a map $P_{\Z,h}$ as in Lemma~\ref{lem:correct}. Let $g_{\Z,h}$ be the $\prec$-least member of $\Z$ extending $h$ if one exists, and $\min_{\prec}\Z$ otherwise.
For $T\subseteq X$, let $\mathcal H_\Z(T)$ consist of the partial labelings $h_{\Z,\mathbf S}$ from Definition~\ref{def:supported-labeling} for which every $S_i$ is contained in $T$. Here all $r\in[d]$ and $1\le u\le\constof{lem:maj}$ are allowed. Define the \emph{available points} and \emph{available concepts} in $\Z$ from $T$ by
\begin{align}
 P_\Z(T)&\coloneqq T\cup\!\!\bigcup_{h\in\mathcal H_\Z(T)} P_{\Z,h}(T),\notag\\
 R_\Z(T)&\coloneqq\{\min_{\prec}\Z\}\cup\{g_{\Z,h}:h\in\mathcal H_\Z(T)\}.\label{eq:candidate-concepts}
\end{align}
\end{definition}

\begin{lemma}\label{lem:availability}
There is a positive integer $\constof{lem:availability}(d)=O(d^2 2^d)$ with the following properties. For every nonempty $\Z\subseteq\C$, both $P_\Z(T)$ and $R_\Z(T)$ increase with $T\subseteq X$. For each $y\in P_\Z(T)$ there is a subset $T_0\subseteq T$ of size at most $\constof{lem:availability}$ with $y\in P_\Z(T_0)$. Similarly, for each $c\in R_\Z(T)$ there is a subset $T_0\subseteq T$ of size at most $\constof{lem:availability}$ with $c\in R_\Z(T_0)$. Moreover, with $M(n)\coloneqq(n+2)^{\constof{lem:availability}}$ for $n\ge0$,
\[
 \max\{|P_\Z(T)|,|R_\Z(T)|\}\le M(|T|)
   =(|T|+2)^{O(d^2 2^d)}.
\]
\end{lemma}
\begin{proof}
If $T\subseteq T'$, then $\mathcal H_\Z(T)\subseteq\mathcal H_\Z(T')$, since each tuple of subsets of $T$ is also a tuple of subsets of $T'$. Monotonicity now follows from Definition~\ref{def:descriptions} and the inclusion-preserving map $P_{\Z,h}$ from Lemma~\ref{lem:correct}.

Put $m\coloneqq d\,\constof{lem:maj}$. For $y\in T$ take $T_0\coloneqq\{y\}$, and for $c=\min_{\prec}\Z$ take $T_0\coloneqq\varnothing$. For the remaining cases, fix $h\in\mathcal H_\Z(T)$, choose a tuple $\mathbf S$ of subsets of $T$ with $h_{\Z,\mathbf S}=h$, and put $U\coloneqq\bigcup_{i=1}^u S_i$. Then $|U|\le ru\le m$ and $h\in\mathcal H_\Z(U)$. For $c=g_{\Z,h}$ take $T_0\coloneqq U$, so $c\in R_\Z(T_0)$ and $|T_0|\le m$. For $y\in P_{\Z,h}(T)$, Lemma~\ref{lem:correct} gives $V\subseteq T$ with $|V|\le\constof{lem:correct}$ and $y\in P_{\Z,h}(V)$. Take $T_0\coloneqq U\cup V\subseteq T$. Then $h\in\mathcal H_\Z(T_0)$ and $y\in P_{\Z,h}(T_0)\subseteq P_\Z(T_0)$, with $|T_0|\le m+\constof{lem:correct}$.

Put $t\coloneqq|T|$. There are at most $m$ choices of $(r,u)$ and at most $\binom tr^u\le(t+1)^{ru}$ tuples $\mathbf S$ for each choice, so $|\mathcal H_\Z(T)|\le m(t+1)^m$. For each $h\in\mathcal H_\Z(T)$, Definition~\ref{def:descriptions} includes $g_{\Z,h}$ in $R_\Z(T)$, and Lemma~\ref{lem:correct} gives $|P_{\Z,h}(T)|\le(t+2)^{\constof{lem:correct}}$. Hence
\[
 |R_\Z(T)|\le 1+|\mathcal H_\Z(T)|,\qquad
 |P_\Z(T)|\le t+|\mathcal H_\Z(T)|(t+2)^{\constof{lem:correct}}.
\]
Thus both cardinalities are at most $(m+1)(t+2)^{m+\constof{lem:correct}}$. We may take $\constof{lem:availability}(d)\coloneqq m+\constof{lem:correct}+\lceil\log_2(m+1)\rceil=O(d^2 2^d)$.
\end{proof}

\subsection{Proper reconstruction or dimension descent}\label{sec:dimension-descent}
\begin{lemma}\label{lem:dimension-descent}
Let $B\subseteq X$, $\varnothing\ne\Z\subseteq\C$, and $r\coloneqq\VC(\Z|_B)>0$. For $\ell\in\Z|_B$, let $a$ be its $\prec$-least extension in $\Z$. At least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item $a\in R_\Z(B)$.
\item There is a set $F\subseteq P_\Z(B)$ of at most $\constof{lem:availability}$ points such that $\Z_F\coloneqq\{c\in\Z:c|_F=a|_F\}$ has $\VC(\Z_F|_B)<r$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $Y\coloneqq P_\Z(B)$, so $B\subseteq Y$. Let $I$ consist of all pairs $(S,w)$ where $S\subseteq B$, $|S|=r$, and $w=(c_\eta)_{\eta\in\bits^S}$ with $c_\eta\in\Z$ and $c_\eta|_S=\eta$ for every $\eta\in\bits^S$. For $(S,w)\in I$ let $E_{(S,w)}\coloneqq\{y\in Y:c_\eta(y)\ne a(y)\text{ for some }\eta\in\bits^S\}$. For $F\subseteq Y$ put $\Z_F\coloneqq\{c\in\Z:c|_F=a|_F\}$. Then
\begin{equation}\label{eq:transversal-dimension}
 F\text{ meets every }E_{(S,w)}
 \quad\Longleftrightarrow\quad \VC(\Z_F|_B)<r .
\end{equation}
If $F\cap E_{(S,w)}=\varnothing$, then $c_\eta|_F=a|_F$ for every $\eta\in\bits^S$. Thus each $c_\eta$ belongs to $\Z_F$ and agrees with $\eta$ on $S$, so $\Z_F$ shatters $S$ (and $|S|=r$). Conversely, if $\Z_F$ shatters an $r$-element $S\subseteq B$, choose $c_\eta\in\Z_F$ with $c_\eta|_S=\eta$ for each $\eta\in\bits^S$. Their tuple $w$ satisfies $F\cap E_{(S,w)}=\varnothing$ because every $c_\eta$ agrees with $a$ on $F$. Since $\VC(\Z_F|_B)\le r$, this proves \eqref{eq:transversal-dimension}.

Since $\VC(\Z|_B)=r$, there is an $r$-element $S\subseteq B$ with $\Z|_S=\bits^S$. Choosing one extension in $\Z$ of each labeling of $S$ gives $(S,w)\in I$. For every $(S,w)\in I$, the tuple $w$ has $|\bits^S|=2^r\le 2^d$ entries. If Lemma~\ref{lem:maj}, applied on $Y$ with target $a$, gives a transversal $F$ of the indexed family $(E_{(S,w)})_{(S,w)\in I}$ with $|F|\le d\,\constof{lem:maj}\le\constof{lem:availability}$, then \eqref{eq:transversal-dimension} gives~\textup{(ii)}.

Otherwise let $((S_j,w_j))_{j=1}^u\in I^u$, with $u\in[\constof{lem:maj}]$, be the sequence of indices selected by Lemma~\ref{lem:maj}. For $j\in[u]$ and $\eta\in\bits^{S_j}$, denote the $\eta$-entry of $w_j$ by $c_{j,\eta}$. For every $y\in Y$,
\[
 \bigl|\{j\in[u]:c_{j,\eta}(y)=a(y)\text{ for every }\eta\in\bits^{S_j}\}\bigr|
 =u-\bigl|\{j\in[u]:y\in E_{(S_j,w_j)}\}\bigr|>u/2.
\]
Thus \eqref{eq:witness-majority} holds with $a(y)$ in place of $e$. Put $h\coloneqq h_{\Z,(S_1,\ldots,S_u)}$. It follows by Lemma~\ref{lem:support} that $B\subseteq\dom h$ and $h(y)=a(y)$ for all $y\in Y\cap\dom h$. Since $B\subseteq Y$ and $h\in\mathcal H_\Z(B)$, both $B$ and $P_{\Z,h}(B)$ are contained in $Y\cap\dom h$. Hence $h|_B=a|_B$ and no $y\in P_{\Z,h}(B)$ satisfies $h(y)\ne a(y)$. By Lemma~\ref{lem:correct}, $a$ extends $h$. If $c\in\Z$ extends $h$, then $c|_B=h|_B=a|_B=\ell$ since $B\subseteq\dom h$. By the $\prec$-minimality of $a$ among the extensions of $\ell$ in $\Z$, no such $c$ precedes $a$. Hence $a=g_{\Z,h}\in R_\Z(B)$, proving~\textup{(i)}.
\end{proof}

\subsection{The compression and reconstruction maps}\label{sec:maps}
\begin{definition}\label{def:candidate-tree}
For $T\subseteq X$, define a rooted tree $\mathcal T(T)$ recursively. Its root is the one-term sequence $(\C)$. A node $v=(\Z_0,\ldots,\Z_j)$ has depth $j$ and associated subclass $\Z(v)\coloneqq\Z_j\subseteq\C$. If $j<d$, then for each $F\subseteq P_{\Z_j}(T)$ with $|F|\le\constof{lem:availability}$ and each labeling $\eta\in\Z_j|_F$, put
\[
 \Z'\coloneqq\{c\in\Z_j:c|_F=\eta\}.
\]
The children of $v$ are precisely the sequences $(\Z_0,\ldots,\Z_j,\Z')$ obtained in this way. Each $\Z'$ is nonempty since $\eta\in\Z_j|_F$. Deleting the last subclass gives the parent of each nonroot node. Nodes of depth $d$ have no children.

Let $L(T)$ be the list of concepts in $\bigcup_{v\in\mathcal T(T)}R_{\Z(v)}(T)$, each appearing once, in increasing order under $\prec$.
\end{definition}

\begin{lemma}\label{lem:retained-set}
Put $k\coloneqq(d\constof{lem:availability}+1)\constof{lem:availability}$. For every realizable sample $(B,\ell)$ there is a set $T\subseteq B$ with $|T|\le k$ such that $\min_{\prec}\{c\in\C:c|_B=\ell\}\in L(T)$.
\end{lemma}
\begin{proof}
Put $a\coloneqq\min_{\prec}\{c\in\C:c|_B=\ell\}$. Every subclass containing $a$ has $a$ as its $\prec$-least extension of $\ell$. Choose a node $(\Z_0,\ldots,\Z_j)$ of maximum depth in $\mathcal T(B)$ subject to $a\in\Z_j$ and $\VC(\Z_{i+1}|_B)<\VC(\Z_i|_B)$ for every $0\le i<j$. The root $(\C)$ satisfies these conditions, and all depths are at most $d$.

We claim that $a\in R_{\Z_j}(B)$. Put $r\coloneqq\VC(\Z_j|_B)$. If $r=0$, every member of $\Z_j$ agrees with $a$ on $B$, so $a=\min_{\prec}\Z_j\in R_{\Z_j}(B)$. If $r>0$, the $j$ strict decreases give $j+r\le\VC(\C|_B)\le d$, hence $j<d$. If $a\notin R_{\Z_j}(B)$, Lemma~\ref{lem:dimension-descent} would give $F\subseteq P_{\Z_j}(B)$ of size at most $\constof{lem:availability}$ such that $\Z'\coloneqq\{c'\in\Z_j:c'|_F=a|_F\}$ has $\VC(\Z'|_B)<r$. Since $a\in\Z'$, appending $\Z'$ to the chosen node would give a child satisfying the same conditions, contrary to maximality of $j$.

For each $0\le i<j$, Definition~\ref{def:candidate-tree} gives $F_i\subseteq P_{\Z_i}(B)$ of size at most $\constof{lem:availability}$ with $\Z_{i+1}=\{c'\in\Z_i:c'|_{F_i}=a|_{F_i}\}$, since $a\in\Z_j\subseteq\Z_{i+1}$. For each $y\in F_i$, Lemma~\ref{lem:availability} gives $U_{i,y}\subseteq B$ of size at most $\constof{lem:availability}$ with $y\in P_{\Z_i}(U_{i,y})$. It also gives $U\subseteq B$ of size at most $\constof{lem:availability}$ with $a\in R_{\Z_j}(U)$. Let $T$ be the union of $U$ and all the $U_{i,y}$. There are at most $j\constof{lem:availability}\le d\constof{lem:availability}$ pairs $(i,y)$, so $|T|\le k$.

By monotonicity, $F_i\subseteq P_{\Z_i}(T)$ for every $0\le i<j$. Since $\Z_{i+1}=\{c'\in\Z_i:c'|_{F_i}=a|_{F_i}\}$ for each such $i$, Definition~\ref{def:candidate-tree} gives $(\Z_0,\ldots,\Z_j)\in\mathcal T(T)$. Thus $a\in R_{\Z_j}(U)\subseteq R_{\Z_j}(T)\subseteq L(T)$.
\end{proof}

\begin{lemma}\label{lem:candidate-count}
For every $T\subseteq X$ with $|T|\le k$, $|L(T)|\le N\coloneqq(d+1)M(k)(2M(k)+1)^{d\constof{lem:availability}}$. In particular, $k+\log_2 N=2^{O(d)}$.
\end{lemma}
\begin{proof}
Fix a node $v\in\mathcal T(T)$ and put $\Z\coloneqq\Z(v)$. By Lemma~\ref{lem:availability}, $|P_\Z(T)|,|R_\Z(T)|\le M(k)$. By Definition~\ref{def:candidate-tree}, each child of $v$ is specified by a set $F\subseteq P_\Z(T)$ of size at most $\constof{lem:availability}$ and a labeling $\eta\in\Z|_F$. Write the pairs $(y,\eta(y))$ for $y\in F$ in any order and pad with a blank symbol to length $\constof{lem:availability}$. There are at most $2M(k)+1$ choices per position, so each node has at most $(2M(k)+1)^{\constof{lem:availability}}$ children. Each of the $d+1$ levels therefore has at most $(2M(k)+1)^{d\constof{lem:availability}}$ nodes. Since each node contributes at most $M(k)$ concepts to $L(T)$, we obtain $|L(T)|\le N$.

By Lemma~\ref{lem:availability}, $\constof{lem:availability}=O(d^2 2^d)$, so $k=O(d^5 4^d)$. Substituting $\log_2 M(k)=\constof{lem:availability}\log_2(k+2)$ in the formula for $N$ gives $\log_2 N=O(d^6 4^d)$.
\end{proof}

\begin{definition}[Compression map]\label{def:compression}
Take $k$ and $N$ from Lemmas~\ref{lem:retained-set} and~\ref{lem:candidate-count}, respectively. Put $I_d\coloneqq[N]$ and fix a linear order $<$ on the subsets of $X$. For $(B,\ell)\in L_\C(\infty)$, put $a\coloneqq\min_{\prec}\{c\in\C:c|_B=\ell\}$. Let $T$ be the $<$-first subset of $B$ of size at most $k$ with $a\in L(T)$, and let $i$ be the position of $a$ in the $\prec$-ordered list $L(T)$. Define
\[
 \kappa:L_\C(\infty)\longrightarrow L_\C(k)\times I_d,\qquad
 \kappa(B,\ell)\coloneqq((T,\ell|_T),i).
\]
\end{definition}
\begin{definition}[Reconstruction map]\label{def:reconstruction}
For $((T,\lambda),i)\in L_\C(k)\times I_d$ let $\rho((T,\lambda),i)$ be the $i$th concept in the $\prec$-ordered list $L(T)$ if $i\le|L(T)|$, and $\min_{\prec}\C$ otherwise.
\end{definition}

By its definition, $\rho$ takes values in $\C$, and the definition of $\kappa$ gives $\rho(\kappa(B,\ell))=\min_{\prec}\{c\in\C:c|_B=\ell\}$. This proves Theorem~\ref{thm:main} for finite $X$ and $d\ge1$. (For $d=0$ the class has a single member. The encoder always retains the empty sample with a single fixed tag, and the decoder always returns that member.)

\begin{remark}
The reconstruction map in Definition~\ref{def:reconstruction} uses only $T$ and $i$. On an encoded sample, $i$ selects a concept $c\in L(T)$ whose restriction to $T$ is the retained labeling $\lambda$. More generally, any binary scheme retaining at most $k$ examples can include $\lambda$ in its tag using $k$ additional bits.
\end{remark}

\subsection{Arbitrary domains}\label{sec:arbitrary}
We adapt the compactness argument of Ben-David and Litman~\cite{BDL}, also used by David, Moran, and Yehudayoff~\cite{DMY} (see also~\cite[Lemma~A.2 and Remark~A.3]{Cai}).

Let $X$ be infinite and let $\varnothing\ne\C\subseteq\bits^X$ have $\VC(\C)\le d$, where $d\ge1$. Fix a well-order $\prec$ on $\C$ and write $a_s\coloneqq\min_{\prec}\{c\in\C:c|_B=\ell\}$ for each realizable sample $s=(B,\ell)$. Take the kernel size bound $k$ and tag set $I_d$ from Section~\ref{sec:maps}, which work for all classes of VC dimension at most $d$ on finite domains.

Let $\mathcal M\coloneqq\{(T,i):T\subseteq X,\ |T|\le k,\ i\in I_d\}$. Consider the compact topological product space $\Omega\coloneqq\bits^{\mathcal M\times X}$, with $\bits$ discrete. For $g\in\Omega$ and $m\in\mathcal M$, write $g_m(x)\coloneqq g(m,x)$. For each realizable sample $s=(B,\ell)$, let
\[
 H_s\coloneqq\bigcup_{\substack{(T,i)\in\mathcal M\\T\subseteq B}}
 \ \bigcap_{x\in X}\{g\in\Omega:g_{(T,i)}(x)=a_s(x)\}.
\]
Each coordinate condition is closed, and the union is finite since $B$ and $I_d$ are finite. Thus $H_s$ is closed.

Fix finitely many realizable samples $s_j=(B_j,\ell_j)$ for $j\in[n]$, and let $F\coloneqq\bigcup_{j=1}^n B_j$. For each $u\in\C|_F$, put $r_F(u)\coloneqq\min_{\prec}\{c\in\C:c|_F=u\}$. Define $u\prec_F v$ to mean $r_F(u)\prec r_F(v)$. Fix $j\in[n]$. If $u\in\C|_F$ satisfies $u|_{B_j}=\ell_j$, then $r_F(u)|_{B_j}=\ell_j$ since $B_j\subseteq F$. Thus $r_F(u)\not\prec a_{s_j}$ by the choice of $a_{s_j}$ in $\C$. Since $a_{s_j}$ itself extends $a_{s_j}|_F$, we have $r_F(a_{s_j}|_F)=a_{s_j}$. By definition of $\prec_F$, it follows that $a_{s_j}|_F=\min_{\prec_F}\{u\in\C|_F:u|_{B_j}=\ell_j\}$.

Since $\VC(\C|_F)\le\VC(\C)\le d$, apply the finite construction with parameter $d$ to $(\C|_F,\prec_F)$, obtaining the compression map $\kappa_F$ and reconstruction map $\rho_F$. For each $j\in[n]$, write $\kappa_F(s_j)=((T_j,\ell_j|_{T_j}),i_j)$, where $T_j\subseteq B_j$, $|T_j|\le k$, and $i_j\in I_d$. The finite-domain case of Theorem~\ref{thm:main}, proved in Section~\ref{sec:maps}, gives the first equality below, and the preceding paragraph gives the second.
\[
 \rho_F(\kappa_F(s_j))
 =\min_{\prec_F}\{u\in\C|_F:u|_{B_j}=\ell_j\}
 =a_{s_j}|_F.
\]
By Definition~\ref{def:reconstruction}, $\rho_F((T,\lambda),i)$ depends only on $T$ and $i$. Hence if $(T_j,i_j)=(T_{j'},i_{j'})$, then $a_{s_j}|_F=a_{s_{j'}}|_F$, and applying $r_F$ gives $a_{s_j}=a_{s_{j'}}$. Thus the assignments $g_{(T_j,i_j)}\coloneqq a_{s_j}$ for $j\in[n]$ extend to a function in $\Omega$. Every such extension belongs to $\bigcap_{j=1}^n H_{s_j}$, since $T_j\subseteq B_j$ for each $j$.

By compactness, there exists $g\in\bigcap_{s\in L_\C(\infty)}H_s$. For $s=(B,\ell)$ choose $(T,i)\in\mathcal M$ with $T\subseteq B$ and $g_{(T,i)}=a_s$ and put $\kappa(s)\coloneqq((T,\ell|_T),i)$. Define $\rho((T,\lambda),i)$ to be $g_{(T,i)}$ if $g_{(T,i)}\in\C$, and $\min_{\prec}\C$ otherwise. Then $\rho$ is proper and $\rho(\kappa(s))=a_s$ for every realizable $s$, with the same $k$ and $I_d$. This proves Theorem~\ref{thm:main}.

\begin{remark}
The subset $\C^{\mathcal M}\subseteq\Omega$ of proper functions need not be closed in $\Omega$. Take $X\coloneqq\mathbb N$ and $\C\coloneqq\{\mathbf 1_{\{n\}}:n\in\mathbb N\}$. For each $n\in\mathbb N$, define $g^{(n)}\in\Omega$ by $g^{(n)}(m,x)\coloneqq\mathbf 1_{\{n\}}(x)$. Then $g^{(n)}_m=\mathbf 1_{\{n\}}\in\C$ for every $m\in\mathcal M$, so $g^{(n)}\in\C^{\mathcal M}$. For each $(m,x)$ we have $g^{(n)}(m,x)=0$ whenever $n>x$. Thus $g^{(n)}$ converges in $\Omega$ to the zero function, which lies outside $\C^{\mathcal M}$ since the zero function on $X$ lies outside $\C$. In the proof above, replacing $g_m$ by $\min_{\prec}\C$ whenever $g_m\notin\C$ preserves membership in each $H_s$, since every witnessing pair $(T,i)$ satisfies $g_{(T,i)}=a_s\in\C$.
\end{remark}

\begin{problem}\label{prob:bounds}
We have not tried to optimize the bound in Theorem~\ref{thm:main}. Does every class of VC-dimension $d$ admit a proper labeled compression scheme of total size polynomial in $d$, or even of size $O(d)$?
\end{problem}

\section*{Acknowledgements and AI Methodology}

I thank Shai Ben David and Shay Moran for their comments on the previous version of the paper.

When I learned of the question from Ben-David et al.~\cite[Section~3]{BDHMSY} in spring 2023, the distinction between proper and improper compression reminded me of that between strong and ordinary honest definitions, which characterize distality and NIP, respectively, in model theory \cite[Theorems~11 and~21]{CS}. This analogy led me to look for a counterexample to proper compression among NIP structures without distal expansions, focusing on the family of vertex neighborhoods in a disjoint union of expander graphs \cite{CSt,JNOdMS}. I thank Atticus Stonestrom and Riley Thornton for discussions related to this approach in spring and fall 2024, respectively.
I want to thank Michael Benedikt for introducing me, in spring 2026 and for unrelated reasons, to the restricted quantifier collapse (RQC) property \cite{BST,FZ,BH}, which also holds in some stable theories, and to a weaker form of distal cell decompositions associated with it. I realized that this condition suffices for proper compression and found a proof by hand for formulas in theories without the finite cover property (see also Chase and Freitag \cite{CF} on equivalence queries). In summer 2026, using GPT-5.6, I obtained proper compression schemes of total size $O((\ell+1)2^\ell)$ for classes of Littlestone dimension $\ell$ (equivalently, for stable formulas \cite{CFModel}). Further direct prompting with GPT-5.6 and GPT-6 yielded little.
The distal and stable cases, at opposite extremes of NIP, suggested applying Simon's type decomposition theorem \cite{SimonDecomposition}. I was able to use it with GPT-6 to prove proper compression for formulas in NIP theories. As in \cite{CS,LS}, the proof required finite VC dimension for auxiliary families obtained by Boolean operations and projection. Using GPT-6 and then GPT-6.2, I was eventually able to remove this assumption (and to improve the proper compression bound to $O(\ell\log\ell)$ for classes of Littlestone dimension $\ell$---I do not discuss this refinement here). I then substantially reworked the proof.

The author was partially supported by the NSF Research Grants DMS-2246598, DMS-2554164 and by the Alexander von Humboldt Foundation.

\end{document}